\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\RequirePackage[unicode,bookmarksnumbered,pdfdisplaydoctitle,
  colorlinks,allcolors=kiwilink]{hyperref}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\kiwirunningheads

\kiwititle{The second intrinsic-volume deficit}{The fastest decay of the second intrinsic-volume deficit of random polytopes}
\kiwiauthor
\date{January 3, 2027}

\begin{document}
\begin{abstract}
Among convex bodies between the unit ball and its double in dimension $d\ge3$, the least relative deficit of the second intrinsic volume of a random hull of $n$ points has order $n^{-2/d}\log n$. One fixed body attains this rate for every positive moment order, for fixed and Poisson sample sizes, and for all sampling densities comparable to uniform. The same body works for floating bodies. In dimension three this gives the smallest possible order of the surface-area deficit for random hulls. It disproves a lower bound suggested by Bárány in 1989.
\end{abstract}
\maketitle

\section*{How fast can the deficit decay?}
Let $P_n$ be the convex hull of $n$ independent uniform points of a convex body $K\subset\mathbb R^d$. For $1\le j<d$, Bárány~\cite[Theorems 2--4]{Barany} showed that the expected deficit $V_j(K)-\mathbb E V_j(P_n)$ has the same order as the floating-body deficit at mass $1/n$. The order is $n^{-2/(d+1)}$ for smooth bodies of positive curvature and $n^{-1/(d-j+1)}$ for polytopes. He suggested that these two classes give the extreme orders~\cite[p.~675]{Barany}. In particular, the surface-area deficit in dimension three would have order $n^{-1/2}$ for every convex body. The general behaviour was still open in his 2008 survey~\cite[\S6]{Survey}. For smooth bodies see also the mean asymptotics under a rolling-ball condition~\cite{BHH} and the variance estimates in~\cite{BFV}.

We disprove the proposed lower bound of order $n^{-2/(d+1)}$ for $j=2$ in every dimension $d\ge3$. The smallest possible order is $n^{-2/d}\log n$. One fixed body attains it for all large $n$. In dimension three the surface-area deficit of this body thus has order $n^{-2/3}\log n$.

The second intrinsic volume is proportional to the mean area of a projection onto a two-plane. For the lower bound we sum cap contributions at many depths. For the upper bound we construct a body in normal coordinates. We separate adjacent planes by small supporting balls so that each projected edge retains a tangent ball at one endpoint. Integration near the other endpoint accounts for the logarithm.

\Needspace{10\baselineskip}
\section*{Part I. The uniform lower bound}
\setcounter{section}{0}
\renewcommand{\theHsection}{I.\arabic{section}}
\renewcommand{\thesection}{I.\arabic{section}}

\section{Results}

Write $B$ for the unit ball. Assume $B\subset K\subset R_0B$ in $\mathbb R^d$, $d\ge3$, $R_0$ fixed. Let $\mu$ be the uniform probability on $K$. Take $P_n$ to be the hull of $n$ iid samples from $\nu$ or of a Poisson process of intensity $n\nu$, in either case with $b^{-1}\mu\le\nu\le b\mu$ for fixed $b\ge1$. Use $V_j(\varnothing)=0$. Write $K[t]$ for the points of $K$ at which every closed cap containing the point has $\mu$-mass at least $t$, and put $t=1/n$. Let
\[
       D_j(K,n)=\frac{\|V_j(K)-V_j(P_n)\|_p}{V_j(K)}
       \qquad\text{or}\qquad
       D_j(K,n)=\frac{V_j(K)-V_j(K[t])}{V_j(K)} ,
\]
where $0<p<\infty$ is fixed in the random cases, using the $p$th root of the absolute $p$th moment also for $p<1$. Set $k=d-j$.

\begin{theorem}
Take $j=2$. Uniformly for the bodies, laws and models above, for large $n$,
\[
                     D_2(K,n)\gtrsim_{d,R_0,b,p}n^{-2/d}\log n. \tag{I.1}
\]
There is a single fixed body between $B$ and $2B$ giving the reverse bound simultaneously in these models. Consequently the infimum over this class has the same order.
\end{theorem}

\begin{theorem}
For $1<j<d$, uniformly for the bodies, laws and models above, for large $n$,
\[
 D_j(K,n)\gtrsim_{d,R_0,b,p}n^{-2/(d-j+2)}\log n .
\]
\end{theorem}
By translation and dilation these lower bounds apply to every fixed convex body with body-dependent constants. We prove the general lower bound first. Part~II constructs the body for $j=2$. We claim no matching upper bound for $j\ge3$.

The idea is to vary the anchor direction in a family of slices. The slice widths must grow appreciably at logarithmically many dyadic depths on average. At each such depth we prescribe the centroid coordinates of a small cap, discard thin caps by an averaged slice estimate, and charge the remaining flags to disjoint cores. A count in an extra sphere of varying anchor directions is essential to the full logarithm.

\section{The deterministic bound and its application}

A cap is the intersection of $K$ with a closed half-space. Its height is the distance from the cutting plane to the parallel support plane on the cap side. Its mass is its $\mu$-measure. Its core is the concentric half of the John ellipsoid of the full cap.

Following the cap-covering method surveyed in~\cite{Survey}, for small $s>0$ take a maximal collection $\mathcal C$ of mass-$s$ caps with disjoint cores. This collection is finite by the core masses. For $C_i\in\mathcal C$ let $H_i$ be its height, $w_1\le\cdots\le w_{d-1}$ its base John ellipsoid semiaxes (suppressing $i$), and
\[
       W_a=\prod_{l=d-a}^{d-1}w_l,\qquad
       U_a(C_i)=W_a\prod_{l=1}^{d-1-a}\frac{H_i}{w_l}
                      \asymp H_i^{d-a}W_a^2/s.
\]
Empty products are one. Here are the comparisons we shall need. We have $s\asymp H_i\prod w_l$, $w_1\gtrsim H_i$, $H_i\lesssim s^{1/d}$ and the volume of any $a$-dimensional projection of $C_i$ is at most $C W_a$. Any mass-$s$ cap with intersecting core lies in a fixed dilation of the John ellipsoid of $C_i$, and conversely with the roles reversed; their heights are comparable, since each is comparable with its cap's minimum width. Constants in the deterministic estimates may depend on $d,R_0$.

To see the box estimates, join a support point to the central unit disk parallel to the base. This gives a disk of radius at least $H_i/R_0$ in the base for small heights. The cap contains a homothetic copy of $K$ of ratio $H_i/(2R_0)$, so the heights are indeed small. Moving each cap point towards zero until it reaches the base costs $O_{R_0}(H_i)$. Thus the cap lies in a box of side lengths comparable to $w_1,\ldots,w_{d-1},H_i$. The cone over the base gives the reverse volume bound.

For the comparison of cores, normalize the John ellipsoid of one cap to the unit ball. If $y$ lies in its core and $x,y$ share a cap of mass $O(s)$, the region symmetric about their midpoint inside $K$ contains a ball of radius $1/4$ at that midpoint as well as $x,y$. Indeed $y+B/2\subset K$ in these coordinates. Its volume is at least $c_d|x-y|$ and at most twice that of the common cap, hence bounded. Apply this observation in both directions at a common core point.

\emph{Cap lemma.} For every $0\le m\le d-3$, set $D=d-m$ and $h=s^{1/D}$. Then
\[
                 \boxed{\displaystyle
                   \sum_{C_i\in\mathcal C} H_i U_{m+1}(C_i)
                         \gtrsim h^2\log(1/s).}
 \tag{I.2}
\]

We first deduce the lower estimate in (I.1), with weights
\[
                     q_i=s H_i^k/\left(\prod_{l=1}^k w_l\right)^2 .
\]

Take $s=2^{-d-1}t$, $D=k+2$, $m=j-2$. Here $q_i\asymp H_i U_{m+1}$. It remains to show
\[
                         D_j(K,n)\gtrsim\sum_i q_i .
 \tag{I.3}
\]
For each $C_i$ designate as good the following graph planes $E$. Namely, in its frame with unit normal $u$ and tangent axes $e_l$, take graphs from $\operatorname{span}(u,e_{k+1},\dots,e_{d-1})$ to $\operatorname{span}(e_1,\dots,e_k)$ with coefficients at most one in absolute value, mapping $u$ to $z$ with $|z\cdot e_l|\le c H_i/w_l$ for $l\le k$. The good planes have Haar probability $\gtrsim\prod_{l\le k}(H_i/w_l)$ and
\[
            |\pi_E\mathrm{core}(C_i)|_j\gtrsim |\pi_E C_i|_j
                          \gtrsim s/\prod_{l\le k}w_l .
\]
The first comparison is by John containment, the second follows by integrating fibers. Each fiber is a bounded-slope graph over the first $k$ tangent coordinates, hence has volume $O(\prod_{l\le k}w_l)$ by the box estimate. A tilted full cap of normal $u+z\in E$ contains $C_i$ and has mass at most $2^d s=t/2$: measuring from a support point of normal $u$, the cut in direction $u+z$ at $-5H_i/4$ contains $C_i$ and lies in the height-$2H_i$ cap in direction $u$, since the box estimate gives $|z\cdot(y-x_0)|\le H_i/4$ on the cap with support point $x_0$. Beyond the cap interpolate towards $x_0$ to bound this scalar product by one quarter of the depth. All constants are uniform over the good chart.

Fix a plane $E$ and $y\in E$. There are at most $O_{d,R_0}(1)$ caps good for $E$ whose projected cores contain $y$. In fact take one such cap $C_*$ and fix a lift $x$ of $y$ in its core. For \emph{every} such $C_i$, its tilted full cap contains $x$, since its normal belongs to $E$ and it contains another (possibly the same) lift of $y$. Thus $x$ shares a cap of mass at most $2^d s$ with every point in $C_i$. By the midpoint comparison above, in the affine coordinates taking the John ellipsoid of $C_*$ to the unit ball, all these caps lie in a bounded ball. Each of their disjoint cores has volume bounded below there, by equal cap masses and John containment. This proves the multiplicity bound.

Let $Y_E$ be the union of the projected cores good for $E$, measurable on the bundle by the finite family, Borel charts and compact cores. The integrated volume $L=\int|Y_E|_j\,dE$ is at least a constant times $\sum_i q_i$. Every point of $Y_E$ is absent from $\pi_E K[t]$ since its whole fiber lies in a cap of mass at most $t/2$. Likewise a given point of $Y_E$ is missed by $\pi_E P_n$ with probability bounded below: the tilted cap has $\nu$-mass at most $b/(2n)$, and if empty of samples the projected hull cannot meet its closed halfspace. Thus
\[
                X=L^{-1}\int|Y_E\setminus\pi_E P_n|_j\,dE
\]
lies in $[0,1]$ with $\mathbb E X\ge c>0$, giving $\mathbb P(X\ge c/2)\ge c/2$. Cauchy–Kubota and $V_j(K)\asymp1$ now prove (I.3) for every fixed $p>0$, with the deterministic argument giving the floating case. This proves the two applications of (I.2).

\section{Slices and productive scales}

We prove (I.2). Fix an orthogonal splitting $\mathbb R^d=F\oplus G$ of dimensions $m,D$. Write points as $(x,y)$, and put
\[
     Q_x=\{y\in G:(x,y)\in K\},\qquad
     g_v(x)=h_{Q_x}(v),\qquad
     \ell_v(x,y)=g_v(x)-v\cdot y \quad(v\in S(G)).
\]
Here $h_{Q_x}$ is the support function, $\ell_v$ is the depth in the slice, and $S(G)$ denotes the unit sphere of $G$. Use all $x$ with $|x|\le1/4$ in the estimates, with unit point mass when $m=0$. Then $Q_x$ contains a fixed ball about zero and lies in $R_0 B^D$. On all of $K$, including the other slices, $\ell_v$ is a nonnegative concave function by convexity of $K$.

For $r>0$ let
\[
              L(x,v,r)=\operatorname{diam}\,
                 \pi_{G\cap v^\perp}\{y\in Q_x:\ell_v(x,y)\le r\}.
\]
For $0<r\le r_*$ with a fixed small $r_*>0$ we have
\[
     c r\le L(x,v,r),\quad
     L(x,v,r)\le L(x,v,2r)\le2 L(x,v,r),\qquad
     \int_{S(G)} L(x,v,r)\,dv\lesssim\sqrt r ,
 \tag{I.4}
\]
with normalized spherical measures. The first two assertions follow from homotheties about a support point using the fixed interior ball. For the last take $e$ uniform in $S(G\cap v^\perp)$. The width $w_e$ of the slice cap in that direction satisfies
\[
     \sqrt r\, w_e
        \le h_{Q_x}(v+\sqrt r\, e)+h_{Q_x}(v-\sqrt r\,e)
                         -2h_{Q_x}(v)+2r .
\]
This follows by using maximizers and minimizers of the $e$ coordinate in the cap. The conditional mean width is at least $c_D L(x,v,r)$ by projecting a diameter segment. Averaging also in $v$, the first two directions after normalization are each uniform, so the mean right side is $2(\sqrt{1+r}-1)\int h_{Q_x}(v)\,dv+2r=O(r)$. This proves (I.4).

Take $r_0=s^{1/(2d)}$ and the dyadic scales $R=2^a r_0$ for integers $a\ge0$ with $2R\le r_*$. Say a scale is productive at $(x,v)$ if
\[
                        L(x,v,2R)\ge(9/8)L(x,v,R).
\]
For each $x$ at least half the $v$ have $L(x,v,r_0)\le C\sqrt{r_0}$. If there are $N$ scales, the terminal width is bounded below by a constant by (I.4), so on those directions the total log growth is at least $\frac12 N\log2-O(1)$. A productive scale contributes at most $\log2$ to that growth, and a nonproductive one at most $\log(9/8)<\frac12\log2$. Hence $\gtrsim\log(1/s)$ scales are productive for each of those directions.

Fix a productive triple $(x,v,R)$, write $L=L(x,v,R)$, and put $\lambda=R/L\lesssim1$. There is a set of directions $\theta\in S(G\cap v^\perp)$ of measure at least $c_D$ on which
\[
     \max_{\substack{y\in Q_x\\\ell_v(x,y)\le2R}}\theta\cdot y
     \ -\max_{\substack{y\in Q_x\\\ell_v(x,y)\le R}}\theta\cdot y
                            \ \ge c_D L .
 \tag{I.5}
\]
Indeed project a diameter realizing $L(x,v,2R)$ onto directions sufficiently close to it. The increase in width is then at least $cL$; on one of the two signs the support increase is at least half of that. Use all such $\theta$ and all $Z\in[R/2,R]$.

\section{Prescribing a cap centroid}

For each flag $(x,v,\theta,Z)$ just described there is a mass-$s$ cap with centroid $g=(x,\bar y)$ satisfying $\ell_v(g)=Z$ and unit normal $u$ of the form
\[
                   u=(\xi,\beta v+\sigma\theta),\qquad \sigma>0 .
\]
We recall the supporting description by cap averages for the Ulam floating body (Huang–Slomka–Werner, p.2~\cite{ref1}). For $w\ne0$ let $J_s(w)$ be the average of $w\cdot z$ on the mass-$s$ cap in that direction. It dominates the average on every measurable set of at least this mass and is convex, being the supremum of linear averages on sets of that mass. Its gradient is the centroid. Indeed the cutting level is continuous in $w\ne0$ by strict monotonicity of mass in the interior cutting range and nullity of hyperplanes. Centroids are continuous by bounded convergence, and the increment of $J_s$ is squeezed between the scalar products of the increment of $w$ with the two centroids.

Let $F_v=F\oplus\operatorname{span}(v)$, and $p=(x,(g_v(x)-Z)v)\in F_v$. The fiber over $p$ contains the center of a full ball of radius $cZ$ inside $K$: interpolate a maximizing point of the slice with $(x,0)$, using weight $Z/g_v(x)$ on the latter and its fixed interior ball. Minimize
\[
                     J_s(\theta+w)-w\cdot p,\qquad w\in F_v .
\]
The objective is at least $c'Z|w|-C$ by taking as a competitor a ball of radius $cZ/4$ displaced from that center by $cZ/2$ along $w$ when $w\ne0$. Its mass is $\gtrsim Z^d\gtrsim s^{1/2}>s$ for small $s$. This proves coercivity at every flag, so a minimizer exists. The gradient condition gives the required projected centroid, with the $G\cap v^\perp$ part of the normal a positive multiple of $\theta$.

Write $H$ for the height of this cap $C$. We have $H\lesssim s^{1/d}=o(R)$ uniformly and
\[
                 |\pi_G u|\gtrsim1,\qquad \sigma\asymp \lambda .
 \tag{I.6}
\]
Indeed $u\cdot g\ge h_K(u)-H\ge1-H$, $|x|\le1/4$ and $|\bar y|\le R_0$ prove the first assertion. Comparing $g$ with a maximizer in the first term of (I.5), the normal support inequality gives $H\ge c_D\sigma L-2R$, proving $\sigma\lesssim R/L$. If $\beta\ge0$, use instead a point of depth zero in $Q_x$; if $\beta<0$, use one of depth $2R$. These exist by the interior ball and the choice of $r_*$. This gives $H\ge|\beta|R/2-2\sigma L$. If $|\beta|$ is bounded below this gives the reverse inequality, and otherwise $\sigma$ is bounded below by the first assertion.

We also need a diameter estimate for a section of the cap. All points $(x,y)$ in the slice with depth at most $R$ have full support deficit in direction $u$ at most $H+R+\sigma L\lesssim R$, by comparison with $g$. Interpolate a pair realizing $L$ toward a common support point of $K$ at $u$, keeping a fraction $cH/R$ of the pair. The resulting two points of $C$ have equal $F$ coordinate (not necessarily $x$), and distance at least
\[
                              cHL/R\gtrsim H/\sigma .
 \tag{I.7}
\]

\section{Removing thin caps}

If $g$ is the centroid of any full cap $C$, then $-(C-g)/d\subset C-g$. Indeed each nonnegative affine functional on $C$ has average at least its maximum divided by $d+1$, by integrating homothetic copies about a maximizing point. Apply this to the supporting slacks. Thus $g$ can be written as a convex combination of any prescribed point of $C$ with weight $1/(d+1)$ and another point of $C$. By concavity,
\[
                         \sup_C \ell_v\le(d+1)\ell_v(g) .
 \tag{I.8}
\]
Moreover the section of $C$ at the centroid's $F$ coordinate $x$ has $D$-volume at least $c s$. Indeed the symmetric set $(C-g)\cap(g-C)$ has volume at least $d^{-d}|C|_d$ by the same inclusion. Its central section parallel to $G$ has volume at least $2^{-D}$ times that of any parallel section by taking midpoints with a point in the reflected section. Its projection to $F$ is bounded, proving the assertion by integration.

Use the following slice estimate. If $Q$ is compact convex of diameter at most $M$ in dimension $D-1$, then
\[
       \int_{S^{D-2}}
        |\{y\in Q:\theta\cdot y\ge h_Q(\theta)-a\}|_{D-1}\,d\theta
                  \lesssim_D M^{(D-2)/2}a^{D/2}.
 \tag{I.9}
\]
After rescaling and translating into a unit ball, use finitely many rotated bounded slope charts $\theta=(p,1)/\sqrt{1+|p|^2}$. Horizontal coordinates $q,q'$ of near-maximizers at slopes $p,p'$ satisfy $(p-p')\cdot(q-q')\ge-Ca$ by adding the two comparisons. At fixed $p+q$ the difference $p-q$ therefore has diameter $O(\sqrt a)$, in dimension $D-2$. The sum coordinate is bounded and last-coordinate fibers have length $O(a)$. Integration gives (I.9), with the rescaling restored.

At fixed productive $(x,v,R)$ set
\[
             H_*=\epsilon\lambda^{2-2/D}h^2/R
\]
for sufficiently small $\epsilon>0$. Suppose a cap of \S~I.4 has $H<H_*$. By (I.8), its section at $x$ lies in the depths $0\le z\le(d+1)R$. In every such depth slice of $Q_x$ the section lies within support depth $a=C H_*/\lambda$ in direction $\theta$, by (I.6), dividing the cap inequality by $\sigma$. The diameters of these depth slices are at most $(d+1)L$ by homothety. Therefore integrating the volume of these near-support layers over $z$ and $\theta$ costs by (I.9) at most
\[
          C R L^{(D-2)/2}(H_*/\lambda)^{D/2}
                          = C\epsilon^{D/2} h^D=C\epsilon^{D/2}s .
\]
For a given $\theta$ admitting any such cap at any $Z\in[R/2,R]$, the layers integrated over $z$ would have volume at least $cs$ by the centroid section bound. By choosing $\epsilon$ small we retain a fixed positive measure of $\theta$ satisfying (I.5) for which all these caps have $H\ge H_*$. Concretely retain directions where the integrated layer volume is below $cs$.

Thus, summing over scales and integrating these retained flags in
\[
                    dx\,dv\,d\theta\,dZ/R ,
 \tag{I.10}
\]
we obtain total measure $\gtrsim\log(1/s)$ by \S~I.3. These conditions are measurable: work in local orthonormal frames for the spherical bundles, using compact sections and their support maxima (upper semicontinuous on the parameter domains for closed-graph compact fibers), and integrate the layer indicators, zero on empty sections. Here $g_v(x)$ is continuous for $|x|\le1/4$, by interior concavity in $x$ and uniform Lipschitz continuity in $v$.

\section{Counting flags at a selected cap}

Take a retained flag and its mass-$s$ cap $C$ as above. Its core meets the core of some selected $C_i$. We bound the measure in (I.10) assignable to $C_i$ by
\[
                                C H_i U_{m+1}(C_i)/h^2 .
 \tag{I.11}
\]
No measurable choices are needed: we give covering supersets using only data of the selected cap.

\emph{Scale multiplicity.} For fixed $v$, the possible scales $R$ are bounded in number independently of $x$ and $\theta$. Indeed every point of a core has $\ell_v$ comparable to the supremum over its cap, by nonnegativity and concavity. In John coordinates a point of the half unit ball can be written with a fixed positive dimensional weight on any prescribed point of the cap and the remaining weight in the unit ball, since the cap lies in the $d$-ball. Use the common core point and (I.8) to get
\[
                            \sup_{C_i}\ell_v\asymp R .
 \tag{I.12}
\]
Here the supremum is over the full cap, not over a slice fixed in advance. This is the reason variation in $x$ does not increase the multiplicity.

\emph{The section ellipsoid.} Let $J_i$ be the full John ellipsoid of $C_i$ and let $P$ be the $m$-volume of its projection to $F$. Write $b_0\le b_1\le\cdots\le b_{D-1}=r$ for the semiaxes of its central section parallel to $G$. Then
\[
    s\asymp P\prod_{l=0}^{D-1}b_l,\qquad
    P r\lesssim W_{m+1},\qquad b_0\asymp H_i .
 \tag{I.13}
\]
For the first assertion, every parallel section of an ellipsoid is contained in a translate of the central one (complete the square), and over the half-sized central projection contains a translate of half the central one. Projecting also onto the longest section axis proves the second assertion by the cap box bound. For the third, the minimum width of $J_i$ is $\gtrsim H_i$ by John containment. On the other hand $J_i$ has width $O(H_i)$ along the normal $u$ of $C$, since $C_i$ lies in a constant dilation of $C$ and $H\asymp H_i$. Use $|\pi_Gu|\gtrsim1$ on the central section. In particular the normalized projection
\[
                            \omega=\pi_Gu/|\pi_Gu|
\]
has components at most $C H_i/b_l$ in absolute value on the section axes $l=1,\ldots,D-1$. Also (I.7), applied inside the dilation of $J_i$ containing $C$, gives $H_i/r\lesssim\sigma$.

\emph{Dyadic angular bins.} Use $\sigma\in(a/2,a]$ for dyadic $a\le1$. Equations (I.6) and the retained height cutoff imply
\[
                  1/R\lesssim (H_i/h^2)a^{-2+2/D}.
 \tag{I.14}
\]
For each fixed $v$, the possible $(x,Z)$ in this bin have measure at most $C P a r$. In fact $g$ belongs to a fixed dilation of $J_i$, so its $x$ ranges over volume $O(P)$. For fixed $x$, the depth $Z=g_v(x)-v\cdot\bar y$ ranges over an interval of length at most the width along $v$ of a constant enlargement of the central section. That width is $O(H_i+a r)=O(a r)$: the width along $\omega$ is $O(H_i)$, $v$ is within $O(a)$ of one of $\pm\omega$ by (I.6), and $H_i/r\lesssim a$.

The possible pairs $(v,\theta)$ have measure at most
\[
                    C a \prod_{l=1}^{D-2} H_i/b_l .
 \tag{I.15}
\]
To check this, put $a_l=H_i/b_l$, and $\xi=\min(a,a_{D-2})$. The component bounds for $\omega$ give a cover of its possible set in $S(G)$ by
\[
                    C\prod_{l=1}^{D-2}(a_l/\xi)
\]
balls of radius $\xi$. Indeed use the spherical box covering argument: omit a largest absolute component (bounded away from zero), and use the remaining coordinates with the Lipschitz graph on each signed patch. The $a_l$ are bounded above, the first $D-2$ are at least $\xi$, and the last is $O(\xi)$ since $H_i/r\lesssim a$. For one covering ball, $v$ is within $O(a)$ of its center or antipode, costing $O(a^{D-1})$ measure. At fixed $v$ the direction $\theta$ is the normalized projection of $\omega$ to $G\cap v^\perp$, with projection length comparable to $a$ since $|\pi_Gu|\gtrsim1$ and $\sigma\in(a/2,a]$. Over the ball this has diameter $O(\xi/a)$, costing $O((\xi/a)^{D-2})$ measure. Multiply these bounds to obtain (I.15).

Thus a factor $a$ from the $(x,Z)$ measure and a \emph{second} factor $a$ from (I.15) offset the denominator in (I.14). By (I.12) we sum only boundedly many scales at each fixed $v$. Consequently the measure (I.10) in the bin, summed over scales, is at most
\[
         C a^{2/D}\frac{H_i}{h^2} P r\prod_{l=1}^{D-2}H_i/b_l
           \lesssim a^{2/D}\frac{H_i}{h^2} U_{m+1}(C_i),
\]
where by (I.13)
\[
         P r\prod_{l=1}^{D-2}H_i/b_l
              \asymp H_i^{D-1}(P r)^2/s
              \lesssim H_i^{D-1} W_{m+1}^2/s
              \asymp U_{m+1}(C_i).
\]
For precision one can use (I.12), (I.14), the $(x,Z)$ image of the fixed enlarged ellipsoid intersected with $|x|\le 1/4$ under $(x,y)\mapsto(x,\ell_v(x,y))$, and the angular box images in (I.15) with closed enlarged inequalities as the measurable covering sets. The supremum in (I.12) is continuous in $v$ by the uniform Lipschitz bound. Summing $a^{2/D}$ proves (I.11). Summing over $i$ and comparing with the lower bound on (I.10) proves (I.2) and the lower estimate. $\square$

\Needspace{10\baselineskip}
\section*{Part II. A fixed body attaining the bound}
\setcounter{section}{0}
\renewcommand{\theHsection}{II.\arabic{section}}
\renewcommand{\thesection}{II.\arabic{section}}

\section{The construction in normal coordinates}

We now specialize to $j=2$ and start afresh with local notation. In the construction $n$ indexes generations until we return to sample size in \S~II.5. The strips of normals where small balls supply the support will be subdivided again. The radius retained at an edge is proportional to the parent radius, independently of the local angular mesh. This distinction makes it possible to sum the cost over all generations.

Write $S=S^{d-1}$ with chordal metric, $q=d-1$, $\beta=2/d$, $\gamma=1-\beta$, and for any nonempty open $U\subset S$ put
\[
         \delta_U(u)=\min(1,\operatorname{dist}(u,S\setminus U)),\qquad
         I(U)=\int_U\delta_U(u)^{-\beta}\,du .
\]
Take $\delta_S=1$. All constants in the estimates below can depend on $d$, but are independent of the generation and angular scale.

\section{One replacement}

At the beginning of a generation we have a support function on $S$ and disjoint open sets $U$, on each of which it agrees with the support of a ball of center $b_0$ and radius $\rho>0$, namely $b_0\cdot u+\rho$. Initially the support is one everywhere, $U=S$ and $\rho=1$. A region need not be connected. In describing the replacement in $U$, first subtract $b_0\cdot u$ and divide by $\rho$, so that the parent support is one there. All functions on $S$ are extended positively homogeneously to $\mathbb R^d$.

Fix $\eta=10^{-4}$ and write $\delta=\delta_U$. Use a maximal disjoint collection of open spherical balls of radii
\[
                         L_s=\eta\delta(s)
\]
centered at points $s\in U$; let $\mathcal D$ be the center set. It is countable, locally finite on $U$, and for every $u\in U$ some $s$ satisfies $|u-s|\le3\eta\delta(u)$ by maximality and the Lipschitz bound on $\delta$. Also
\[
               \sum_{s\in\mathcal D}L_s^{q-\beta}\le C I(U)
 \tag{II.1}
\]
by integration on the disjoint balls. Use the planes $p_s(u)=s\cdot u$. For every distinct pair $s,t$ with $\Delta=|s-t|\le 10\max(L_s,L_t)$ put
\[
       c=\frac{s+t}{|s+t|},\qquad a=\frac{|s+t|}2=\sqrt{1-\Delta^2/4}.
\]
Include the ball support
\[
          g_{st}(u)=\epsilon+
                       \big(a-\epsilon(1-\Delta^2)\big)c\cdot u ,
 \tag{II.2}
\]
where $0<\epsilon\le 10^{-3}$ will be chosen small depending only on $d$. Remove duplicate functions. The new local support $F$ is the supremum of the planes and these balls, together with the planes $v\cdot u$ for $v\in S\setminus U$. This is a convex homogeneous function as a supremum of supports. On $S$ the identities
\[
 \begin{aligned}
 g_{st}(u)-\tfrac12(p_s(u)+p_t(u))
         &=\epsilon[1-(1-\Delta^2)c\cdot u]\ \ge\epsilon\Delta^2,\\
 1-g_{st}(u)&=1-a-\epsilon\Delta^2+
              (a-\epsilon(1-\Delta^2))(1-c\cdot u)
\\ &\ge \tfrac1{10}(\Delta^2+|u-c|^2)
 \end{aligned} \tag{II.3}
\]
show the separation and the containment in the parent ball. The nearest-plane estimate gives
\[
                   0\le1-F(u)\le5\eta^2\delta(u)^2
                                  \qquad(u\in U).
 \tag{II.4}
\]
Outside $U$ equality $F=1$ holds; there the extension is differentiable away from zero, with the same derivative as the Euclidean norm, by (II.4).

\subsection{Local finiteness and ties}

Throughout $U$ the extra planes from $S\setminus U$ are strictly below the maximum, since their deficit is at least $\delta(u)^2/2$. Every active center $s$ of a plane satisfies $|s-u|\le3\eta\delta(u)$ by comparison with the nearest plane. Two active planes would have centers so close that (II.2) was inserted for them, contradicting (II.3). Thus \emph{at most one active plane} occurs. An active ball has
\[
          \Delta,\ |u-c|\le 8\eta\delta(u)
\]
by (II.3)–(II.4); its two centers are within $16\eta\delta(u)$ of $u$. By packing, all active functions on $|u-s|\le10 L_s$ for a fixed $s\in\mathcal D$ therefore come from a list of at most $C_d$ functions: the relevant centers are within $40L_s$ of $s$ and have $L_t$ comparable with $L_s$. These balls stay inside $U$. These bounds also show that the supremum is locally a finite maximum: a sequence of nearly maximizing functions satisfies the same center bounds with a slight constant enlargement. The smaller charts $|u-s|\le4L_s$ cover $U$.

On a small chart, for any active ball, $\Delta\asymp L_s$ by disjointness of the net balls and the bounds just proved. Comparing (II.2) with the larger of its two defining planes gives
\[
           \left|\frac{s'-t'}{|s'-t'|}\cdot u\right|
                         \le C\epsilon L_s
 \tag{II.5}
\]
for the centers $s',t'$ of that pair: use the first line of (II.3) and $1-c\cdot u=|u-c|^2/2=O(L_s^2)$. Thus the ball regions are confined to thin strips.

A child region is the open set in $U$ on which a particular ball is the \emph{unique} maximizer. These are disjoint; on each, undoing the normalization, the new support is that of a ball of radius $\epsilon\rho$. Only these child regions are refined in the next generation. On the tie set in $U$, at least one ball is active. This set is locally contained in the equality loci of pairs of distinct functions on the finite lists, hence in a finite union of affine hyperplane sections of $S$. At every tie on a small chart the active support points have mutual distances $O(\rho L_s)$ in original coordinates. Indeed each active plane has point $s'$ at distance $O(L_s)$ from $u$ in normalized coordinates. For a ball its point is $(a-\epsilon(1-\Delta^2))c+\epsilon u$, also within $O(L_s)$ of $u$ by (II.3)–(II.4).

\subsection{Contraction of the costs}

We claim that for the child regions $V$ of $U$,
\[
                         \sum_V I(V)\le C_d\epsilon^\gamma I(U).
 \tag{II.6}
\]
In a small chart about $s$ their total area is at most $C\epsilon L_s^q$ by (II.5) and the bounded list. For $0<h\le L_s$ the part within distance $h$ of the complement of its own child region has area at most $C h L_s^{q-1}$. Indeed a nearby boundary of a child must give a pair equality on the larger chart: one may travel on a short geodesic to the nearest complement point. The relevant portion of each equality sphere has an $h$-neighborhood of area at most $C h L_s^{q-1}$ in the chart. To see the bound uniformly even for small spheres, intersect the affine hyperplane with $S$. A sphere of dimension $q-1$ and radius at most a constant times $h$ costs one bounded multiple of a radius-$h$ ball. Otherwise its part in a ball of radius $O(L_s)$ has an $h$-net of size $O((L_s/h)^{q-1})$, by the usual area comparison for a sphere (a cap of chordal radius smaller than its radius has area comparable to that chordal radius to power $q-1$; otherwise use the whole sphere). Degenerate singleton sections cost no more.

For $\delta_V\ge\epsilon L_s$ use the area bound, and below that threshold decompose dyadically using the boundary-neighborhood estimate. Since $\beta<1$, the total integral on the small chart is at most $C\epsilon^{1-\beta}L_s^{q-\beta}$. Sum (II.1) to prove (II.6). Fix $\epsilon$ small enough to make this contraction factor at most $1/2$.

\section{Gluing, convergence and retained contacts}

On each $U$ of the current generation replace its former ball support by $b_0\cdot u+\rho F(u)$, leaving the support unchanged elsewhere. This piecewise prescription, rather than adding the generators as unrestricted competitors on other regions, is intentional.

Each resulting function is a support function. For the first generation this follows from the definition of $F$. More generally, restrict the homogeneous function to an affine line not containing zero. The open regions to be modified cut out disjoint intervals. On each such interval the replacement is convex and agrees at the finite endpoints with the old function, with one-sided derivatives from the interval unchanged: the old support on the interval is a ball support, and (II.4) gives the same first-order behavior there. Thus replacing any finite number of intervals preserves convexity on the line, by the one-sided derivative criterion. Take pointwise limits over the intervals. On lines through zero convexity follows from homogeneity and positivity, since the total loss on the sphere over all generations is at most $5\eta^2/(1-\epsilon)$ by (II.4). This proves convexity, hence the support assertion by the support representation of finite sublinear functions.

Write $h_n$ for the support after $n$ generations in this construction only, and $h_\infty$ for the uniform limit. Supports decrease and the limiting body $K_*$ satisfies
\[
                   \tfrac12 B\subset K_*\subset B .
\]
For clarity, in a region $U$ with parent support $h_U(u)=b_0\cdot u+\rho$ put $c_*=5\eta^2/(1-\epsilon)$. The following estimates hold:
\[
 \begin{array}{ll}
 h_\infty(x)\ge h_U(x)-c_*\rho\delta_U(x)^2
                        &(x\in U),\\[2mm]
 h_\infty(x)\ge h_U(x)-c_*\rho |x-w|^2
                        &(x\notin U,\ w\in\overline U).
 \end{array} \tag{II.7}
\]
Here and below the variables in these estimates are unit directions. The first follows by summing (II.4), since all later regions through $x$ are nested in $U$ and their radii decrease geometrically. The second holds vacuously at the root. To verify it inductively let $V$ be a child, with ball support $g$ of radius $\rho'=\epsilon\rho$, and $w\in\overline V$. If $x\in U\setminus V$, immediately after replacement the support at $x$ is at least $g(x)$. Future losses occur only if $x$ lies in some other child $V'$, and by the first line are at most $c_*\rho'\delta_{V'}(x)^2\le c_*\rho' |x-w|^2$.

If $x\notin U$, observe first that at any point $w\in U$ where this child ball is active, including a tie, we have
\[
                         |w-c|\le 16\Delta .
\]
Indeed $|w-c|\le 8\eta\delta(w)$ above, and $\Delta$ is at least the larger of the two center radii, each at least $(1-16\eta)\eta\delta(w)$. This also holds in the closure. Thus (II.3) gives, on the whole sphere,
\[
             h_U(x)-g(x)
                    \ge\frac{\rho}{10}(\Delta^2+|x-c|^2)
                    \ge c_*\rho |x-w|^2 ,
 \tag{II.8}
\]
since $2\cdot16^2 c_*<1/10$. The parent estimate for $x\notin U$ now proves $h_\infty(x)\ge g(x)$, finishing (II.7).

Consider a tie direction $w\in U$ and \emph{any} ball $g$ active there, with radius $\rho'$; it need not be uniquely active anywhere. Then
\[
                       h_\infty(x)\ge g(x)-c_*\rho'|x-w|^2
                                        \qquad(x\in S).
 \tag{II.9}
\]
Inside $U$ this is the same loss estimate using that $w$ lies in no open child. Outside $U$ use (II.8) and the second line of (II.7). If $p$ is the point of this ball supported at $w$, then $g(x)=p\cdot x+\rho'(1-w\cdot x)$. Thus (II.9) implies
\[
                            p+(\rho'/2)(B-w)\subset K_* .
 \tag{II.10}
\]
In particular the support point is retained.

In fact at each tie the whole face is unchanged in the limit. Near that direction the difference between the support immediately after the replacement and $h_\infty$ is bounded by $c_*\rho'|x-w|^2$ as just seen, and vanishes at $w$. Thus the directional derivatives agree. For any convex body $A$, the directional derivative of its support at $w$ in direction $v$ is the maximum of $v\cdot y$ over its support face there (use maximizing points and compactness), so these derivatives determine the face. At the replacement the face is the convex hull of the finitely many active support points by the local maximum representation, and it stays so. Directions of strict plane activity are left unchanged as well.

\section{Almost every planar projection}

Let $E$ be a Haar plane through zero, and write $\pi=\pi_E$. Almost surely the great circle in $E$ meets each of the countably many equality spheres from \S~II.2 in at most two points: a nontrivial affine hyperplane section has this property unless the whole great circle lies in the hyperplane, an event of probability zero. The number of regions, centers and lists over all generations is countable. For each support direction in the circle the face of the projection is the projection of the full face.

At every finite generation the projected boundary is covered by the following sets: the projected faces from earlier and current ties, the countably many projected plane points, and the points on circular arcs from the current open ball regions. This follows inductively from the pointwise rule for refinement and the persistence of faces. The tie faces in the plane are segments or points. On the remaining open regions the support point is the projected center plus $\epsilon^n$ times the unit normal after $n$ replacements, so those arcs have total length at most $2\pi\epsilon^n$. It follows that the countably many persistent projected edges cover the limit projected boundary up to arclength zero: perimeters converge by Hausdorff continuity, while the total length of edges already recorded is at least the perimeter at that generation minus $2\pi\epsilon^n$. Distinct edge interiors do not overlap. The radial triangles from zero to the edges therefore cover the projected body up to area zero with disjoint interiors.

At a tie on the small chart about $s$ an edge has length $A\le C\rho L_s$ by \S~II.2.1, and has at least one endpoint given by a ball support point, since there is at most one plane among all the active functions. Thus for its endpoint lifts $p_0,p_1$ in the supporting face, with normal $w$, we may take
\[
                p_1+a(B-w)\subset K_*,\qquad
                         a=\epsilon\rho/2,
 \tag{II.11}
\]
by (II.10). Each chart produces at most $C_d$ such edges for almost every $E$, by its bounded list of equality spheres. The probability the great circle hits the chart is $O_d(L_s^{d-2})$, since the center must be within $4L_s$ of $E$ (use a uniform sphere point in coordinates of a fixed plane). Charts may overlap; use their counts as upper bounds.

\section{Integration}

Now write $n$ for the sample parameter and $t=1/n$. Consider one projected edge as in (II.11) with positive length $A$. Use coordinates
\[
          z=(1-\lambda)p_0+\lambda p_1,\qquad y=(1-v)z,
                          \quad 0<\lambda,v<1 .
\]
For $v\le1/2$ the symmetric volume at $y$ satisfies
\[
 |(K_*-y)\cap(y-K_*)|_d\ \gtrsim_d\
       A\min(\lambda,1-\lambda)(a\lambda)^{(d-2)/2} v^{d/2}.
 \tag{II.12}
\]
Indeed $\lambda$ can vary symmetrically by $\min(\lambda,1-\lambda)/4$, and at every perturbed point $z'$ the translate $z'+(a\lambda/2)(B-w)$ lies in $K_*$ by (II.11) and convexity. For $v\le a\lambda/2$ one can simultaneously add $-vw/8+\xi$ with $\xi$ perpendicular to $w,p_1-p_0$ and $|\xi|\le\sqrt{a\lambda v}/8$, by squaring the norm. In $(1-v)K_*+vK_*$ use this variation in the first summand, and $vB/2$ from the second to restore the shift and supply a centered normal interval of half-length $v/4$. This gives (II.12) by orthogonality and $|p_1-p_0|\ge A$. For $v>a\lambda/2$ use the $v/2$-ball directly in the perpendicular directions since $v\gtrsim\sqrt{a\lambda v}$. For $v\ge1/2$ a ball of radius $1/4$ about $y$ lies in $K_*$.

The probability of a projected miss at $\pi y$ is at most $C\exp(-c_b n M)$ where $M$ is the symmetric volume. Indeed, center at $y$ and normalize the John ellipsoid of the symmetric intersection to the unit ball. Fix a regular simplex centered at zero with vertices on the sphere of radius $1/2$. Small fixed balls about its vertices lie in the unit ball, and one point from each still surrounds zero by continuity of barycentric coordinates. By John containment each ball has sampling mass at least $c_b M$ in the original coordinates. A union bound over the $d+1$ balls proves the estimate in both models. The floating miss indicator has the same bound with adjusted constants by the cap mass lower bound $M/(2|K_*|_d)$. Taking an $L^p$ norm of the indicator only changes constants.

Use Minkowski for $p\ge1$ and the first moment for $p<1$. In the projected radial triangle the area Jacobian is at most $A$. The part $\lambda<t$ costs at most $At$. Integration in $v\le1/2$ using (II.12) and then in $\lambda\ge t$ costs at most
\[
 C_{d,p,b}\,t^\beta (A/a)^\gamma
         \int_t^1 \min(\lambda,1-\lambda)^{-\beta}\lambda^{-\gamma}\,d\lambda
                   \lesssim_{d,p,b} t^\beta(A/a)^\gamma\log n .
\]
The first term $At$ is absorbed since $A,a$ are bounded; the part $v\ge1/2$ costs exponentially little on the whole projection. For each edge $(A/a)^\gamma\lesssim\epsilon^{-\gamma}L_s^\gamma$. Averaging over planes with the chart-hit bound gives total multiplicative cost at most
\[
       C_d\epsilon^{-\gamma}\sum_U\sum_{s\in\mathcal D(U)}
                         L_s^{d-2+\gamma}
              \lesssim_d \epsilon^{-\gamma}\sum_U I(U)<\infty ,
\]
since $d-2+\gamma=q-\beta$ and (II.6) makes the generation sums geometric. The chart-hit bounds are measurable and avoid any need to choose lifts across planes. Cauchy–Kubota now proves the upper bound on the relative deficit. Finally dilate $K_*$ by two, which preserves the relative statements and puts the body in the stated sandwich. $\square$

\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
Lean verifies the index-two theorem and the lower bound in Part~I for every $1<j<d$. The formal lower bound at index two counts projected points directly and bypasses the cap lemma (I.2). For the upper bound, Lean uses six patches to bound the probability of a projected miss in place of the John ellipsoid argument of \S~II.5. For general $j$, the formal proof applies the two-row estimate to parallel sections of dimension $d-j+2$ and averages over rotations. Both formal statements define volume by a projection integral. Its identification with the Steiner coefficient up to a constant uses the classical Cauchy--Kubota formula~\cite[(1)]{BHH}. The constant cancels in the relative deficit.

Both written proofs and the index-two Lean proof are in version 3.0.0. The \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/503239132a75fc5812efbc9af83b71ef9f0b1d01/formalization/R550-SCOPE.md}{extended formalization} includes the Lean proof for general $j$, added on 31 December 2026 in version 4.0.0 (\doiref{10.5281/zenodo.25844374}), after the \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/projects/random-convex-hulls/r550-random-hull-intrinsic-deficit/SECOND-LOG.md}{archive release}~\cite{Archive}.

The accompanying package contains 154 Lean source files.

\kiwideclarations{Archive}{the index-two theorem and the general lower bound}{OpenAI's GPT-6.3 Astra drafted and revised the manuscript. Anthropic's Claude reviewed three successive drafts.}

\end{document}